\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{144D64}
\definecolor{cut}{HTML}{B04A18}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Single-site critical droplets for arbitrary atomless couplings in the Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Edwards-Anderson model, critical droplets, ground states, excitation metastates, atomless disorder}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468571}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\markevent}{\mathcal E}
\newcommand{\bd}{\partial_{\mathrm{in}}}
\newcommand{\M}{\mathcal M}
\newcommand{\Fint}{F^{\mathrm{int}}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Single-site critical droplets for arbitrary atomless\\couplings in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
How many spins must change to reverse the spin product on one bond at
minimum energy? In the zero-field Edwards--Anderson model on $\Z^d$,
$d\ge2$, with independent identically distributed couplings of any
atomless real law, we identify a positive density of bonds where flipping
one prescribed endpoint suffices. A finite pattern of couplings excluding
the bond pairs the two sets of constrained minimizers by this flip, for
every value of the bond and every feasible boundary cost. At these bonds
the flip is almost surely the unique minimizing finite reversal in every
ground state. For each excitation metastate satisfying X1--X4, the
critical droplet is the same singleton throughout the conditional support
for almost every disorder realization. The construction needs only two
distinct support values of one sign, however close. Replacing the spins
in each cube by the spin at a common uniformly chosen offset never
increases the mean number of disagreements inside the union of the cubes.
\end{abstract}

\section{Reversing the product on a bond}

Consider an Ising system at zero temperature. Varying the coupling on
a bond $b=xy$ changes the energy by the same amount for all configurations
with the same product $\sigma_x\sigma_y$. To determine what happens at a
switch between the two products, one can therefore minimize separately
in the two classes. Even though the constraint involves just two sites,
the minimizing configurations may differ far from the bond. We show
that a finite pattern around $b$ pairs every constrained minimizer
with one at the opposite product by flipping $x$ alone. This works
even for atomless laws with all coupling magnitudes
in $[1,1+\delta]$ for arbitrarily small $\delta>0$.

Let $(V,E)$ be the nearest-neighbor lattice $\Z^d$. We orient a bond
only to designate its first endpoint. For $e=uv$ write
$\sigma_e=\sigma_u\sigma_v$ with $\sigma_v\in\{-1,1\}$.
A finite set $A\subset V$ has internal edges $E(A)$, inner vertex
boundary $\bd A$ consisting of sites of $A$ adjacent to $V\setminus A$,
and internal Hamiltonian
\[
 H_A(\sigma)=-\sum_{e\in E(A)}J_e\sigma_e .
\]
An exterior system can contribute an arbitrary cost
$W(\sigma|_{\bd A},\xi)$, where $\xi$ ranges over a finite set of
exterior assignments. We allow $+\infty$ to prohibit assignments and
require that some assignment have finite cost. All other values are real.
The total energy is $H_A+W$. This includes fixed boundary spins and
arbitrary interactions outside $A$ which touch $A$ only on $\bd A$.

Write $\sigma^S$ for reversal of the spins on $S$, and $\partial S$ for
the edges with exactly one endpoint in $S$. For a full configuration
define the half-energy change of a finite flip by
\[
 Q_\sigma(S)=\sum_{e\in\partial S}J_e\sigma_e .
\]
A ground state has
$Q_\sigma(S)\ge0$ for every finite $S$. Its intrinsic cost of reversing
$b$ is
\[
 \Fint_b(J,\sigma)=
 \inf\{Q_\sigma(S): S\subset V\text{ finite},\ b\in\partial S\}.
\]
The excitation formulation also records the state selected by
minimization at the opposite product. If the two states differ on a
finite set up to global reversal, this set is the critical droplet.
Section~\ref{sec:excitation} gives the precise definitions.

\begin{theorem}\label{thm:main}
Let $d\ge2$ and let $(J_e)_{e\in E}$ be independent with a common
atomless probability law $\nu$ on $\R$. There are a sign $s\in\{-1,1\}$
and, for each oriented bond $b=xy$, a finite cube $A$ centered at $x$
with $x,y$ in its interior and an event $\markevent_b$ of positive
probability determined by $(J_e)_{e\in E(A)\setminus\{b\}}$.
Call $b$ marked on this event and put
\[
 h_v=\sum_{\substack{e\ni v\\ e\ne b}} |J_e|,\qquad v=x,y .
\]
The marks are translates for each fixed direction and have the following
properties.

\smallskip
\noindent\textup{(i) Finite systems.}
On $\markevent_b$, for every $J_b\in\R$ and every feasible cost $W$
as above, let $\M_+$ and $\M_-$ be the minimizing sets for $H_A+W$
under $s\sigma_b=+1$ and $s\sigma_b=-1$, with minimum energies
$L_+$ and $L_-$. Then
\begin{equation}\label{eq:pair}
 \M_-=\{(\sigma^{\{x\}},\xi):(\sigma,\xi)\in\M_+\},
 \qquad L_--L_+=2(h_x+sJ_b).
\end{equation}

\smallskip
\noindent\textup{(ii) Ground states.}
Almost surely, at every marked bond and for every ground state $\sigma$,
the unique finite set attaining $\Fint_b(J,\sigma)$ is $\{x\}$, and
\[
 \Fint_b(J,\sigma)=|h_x+sJ_b|.
\]

\noindent\textup{(iii) Excitation metastates.}
For each joint law of the disorder and excitation data satisfying
X1--X4 of Section~\ref{sec:excitation} with disorder marginal $\nu^E$,
for $\nu^E$-almost every $J$, every point in the conditional support
given $J$ satisfies, simultaneously at all marked bonds,
\[
 \alpha^b=\alpha^{\{x\}},\qquad D_b=\{x\},\qquad F_b=|h_x+sJ_b|.
\]
Here $\alpha$ is the unconstrained state, $\alpha^b$ its opposite-product
excitation and $F_b$ the flexibility. The exceptional disorder set may
depend on the joint law.

\smallskip
\noindent\textup{(iv) Density.}
For $Q_L=[-L,L]^d\cap\Z^d$ and each positive coordinate direction $e_i$,
almost surely
\[
 \lim_{L\to\infty}
 \frac{\#\{x\in Q_L:x+e_i\in Q_L,\ (x,x+e_i)\text{ marked}\}}
      {\#\{x\in Q_L:x+e_i\in Q_L\}}
 =\Prob(\markevent_{(0,e_i)})>0 .
\]
\end{theorem}

Both product classes in (i) are feasible because $x$ is interior.
The value $J_b=-s h_x$ equalizes the minima. It can lie outside
the support of $\nu$. For instance, if all couplings are positive,
the construction uses $s=1$ and the switch occurs at a negative
coupling. In this example, resampling $J_b$ independently leaves the
preferred product unchanged at every marked bond.

\paragraph{Earlier results.}
Arguin and Hanson \cite[Assumption~3.2 and Proposition~3.3, p.~7]{AH}
proved a uniform positive lower bound on the probability of a prescribed
singleton droplet at an interior bond in a finite box. They assumed
that for some $r\ge0$ both
\[
 \Prob(|J_e|\le r)>0 \quad\text{and}\quad \Prob(|J_e|>d\,3^d r)>0 .
\]
Their construction uses a shell of strong bonds of one sign, with weak
bonds connecting it to its surroundings and to the center.
Newman and Stein \cite[pp.~4, 22]{NS}, for symmetric continuous laws
of full real support and finite variance, observed that a positive
fraction of bonds have finite critical droplets in any ground state.
They omitted the proof of that observation and left the size unspecified.

Pei \cite[Theorem~G, pp.~7--8, and Section~16]{Pei} obtained singletons at
positive density for every X1--X4 conditional support in the sense of
part~(iii), together with the intrinsic conclusion for all ground states,
under a separation condition (C5) on the support of $|J_e|$. That
condition holds, for example, when zero belongs to the support or
the support is unbounded. Remark~16.10 of \cite{Pei} identifies the
gap for narrowly supported magnitudes. Theorem~\ref{thm:main} removes
the separation condition. It requires no symmetry, density or moment
assumption on the atomless law.

\paragraph{How a small difference in strength suffices.}
We arrange nearly constant magnitudes $M$ within cubes and $m<M$
between cubes, with signs chosen to make all these interactions
ferromagnetic after a change of spins. To compare a configuration to one
that is constant in each cube, choose a representative spin at the
\emph{same offset} in each cube. Averaged over the offset, the number of
disagreements across the resulting faces is at most the original number
of disagreements. The factor one in this comparison makes every positive
difference $M-m$ useful. A minimizer can afford a disagreement inside a
cube only if replacing the spins incurs a compensating cost farther out,
or if a product constraint forces a defect. Iteration bounds the number
of disagreements in the central cube even in the constrained case.
An intact shell then reduces the choice of the defect to a comparison
of the two endpoints.

\section{A finite pattern and the comparison on cubes}\label{sec:cubes}

Choose $s\in\{-1,1\}$ and $0<m<M$ with $sm,sM$ in the support
of $\nu$. This is possible since some open half-line has positive
mass and an atomless law cannot concentrate that mass at a single
point. For $v\in A$ set
\[
 t_v=s^{\sum_{i=1}^d(v_i-x_i)}\sigma_v .
\]
Adjacent exponents differ by one, so the transformed coupling on
$e\in E(A)$ is $sJ_e$, and $t_xt_y=s\sigma_b$. This change of variables
preserves the allowed form of the boundary cost.

\subsection{Choice of scales and of the event}

Let $g=M-m$. Choose an integer $R>8dM/g+4$ and set $n=2R+1$.
Use the cubes
\[
 B_z=x+nz+Q_R,\quad z\in\Z^d,\qquad
 A_j=\bigcup_{\norm{z}\le j} B_z .
\]
The large radius $R$ supplies room for a shell around $b$.
For $C=4dMn^{d-1}$ choose an integer $K\ge1$ such that
\begin{equation}\label{eq:scale}
 \left(1+\frac{g}{2C}\right)^K>2dn^d(2K+1)^d .
\end{equation}
The left side grows exponentially in $K$, the right side polynomially.
Take $A=A_{K+1}$. The extra layer leaves its inner boundary untouched
in every comparison. Finally choose
\[
 0<\epsilon<\min\left\{\frac m2,\frac g4,\frac{M}{2d+1}\right\},
 \qquad 2\epsilon |E(A)|\le g/8 .
\]
Thus the entire error from approximating the prescribed weights
can be made small compared with the gain from a single disagreement.

For every $e\in E(A)\setminus\{b\}$ impose
\begin{equation}\label{eq:pattern}
 |sJ_e-M|<\epsilon\quad\text{within each cube},\qquad
 |sJ_e-m|<\epsilon\quad\text{between cubes}.
\end{equation}
Define $\markevent_b$ by these conditions together with $h_x<h_y$.
The intervals have positive mass by the choice of $m,M,s$.
After conditioning on \eqref{eq:pattern}, the bonds entering $h_x$
and $h_y$ form two disjoint families of $2d-1$ independent variables
each, all subject to the same restriction within $B_0$. The two sums
are therefore independent, identically distributed and atomless.
Their strict ordering in the required direction has probability $1/2$.
This proves positivity even for singular atomless laws.

\subsection{Counting disagreements}

For the moment replace $sJ_b$ by $M$. This adds a constant on
each fixed-product class. Denote the resulting positive transformed
weights on $E(A)$ by $w_e$ and write
\[
 P(t)=\sum_{e=uv\in E(A)}w_e\,\mathbf 1_{\{t_u\ne t_v\}} .
\]
We call an edge with unequal transformed spins broken. Up to an additive
constant the temporary total energy divided by two is $P(t)$ plus
half the exterior cost expressed in the new spins.

Fix $t$ and write $U_j$ and $V_j$ for the numbers of broken edges in
$E(A_j)$ within cubes and between cubes, respectively. For $a\in Q_R$
replace the spins in every $B_z\subset A_j$ by the single value
$t_{x+nz+a}$. Leave all other spins fixed. Denote the result by $t^{[a]}$,
with $j$ understood.

\begin{lemma}[Common offset]\label{lem:offset}
For any assignment $t$ and $1\le j\le K$, the mean over the $n^d$
choices of $a$ of the number of broken edges of $t^{[a]}$ in
$E(A_j)$ is at most $U_j+V_j$.
\end{lemma}

\begin{proof}
Consider two adjacent cubes $B_z,B_{z+e_i}\subset A_j$. Their
representatives are the endpoints of the straight path of length $n$
from $x+nz+a$ in direction $e_i$, contained in their union.
The new configuration breaks either zero or all $n^{d-1}$ edges
across this face. In the latter case at least one edge of the path
was broken in $t$. Hence the contribution of the face is at most
$n^{d-1}$ times the number of old breaks on its path.

Sum over the faces, each oriented in its positive coordinate direction,
and all offsets. A fixed old edge can occur only on paths in its own
direction and transverse row. If its lower endpoint is $u$ and its
direction $e_i$, each possible start has the form
$u-ke_i$ with $0\le k<n$. A start determines its cube and offset
uniquely, and hence the adjacent pair. Figure~\ref{fig:paths} shows
this count. The edge thus occurs at most $n$ times. After averaging
over offsets the coefficient of each old break is at most
$n^{d-1}n/n^d=1$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.63cm,y=0.40cm]
\foreach \i/\name in {0/{B_{z-e_i}},5/{B_z},10/{B_{z+e_i}}}{
  \filldraw[fill=ink!6,draw=ink!40] (\i-0.48,-0.54) rectangle (\i+4.48,0.54);
  \node[font=\small] at (\i+2,1.24) {$\name$};
}
\draw[ink!65] (0,0)--(14,0);
\foreach \i in {0,...,14}{\fill[ink] (\i,0) circle[radius=1.5pt];}
\draw[cut,line width=2pt] (7,0)--(8,0);
\draw[cut!60,densely dashed] (7,-0.55)--(7,-5.5) (8,-0.55)--(8,-5.5);
\foreach \i in {1,...,5}{
 \draw[ink,line width=0.9pt] (\i+2,-\i) -- (\i+7,-\i);
 \fill[ink] (\i+2,-\i) circle[radius=1.65pt] (\i+7,-\i) circle[radius=1.65pt];
 \draw[cut,line width=1.65pt] (7,-\i)--(8,-\i);
}
\end{tikzpicture}
\caption{A single transverse row for the counting argument with $n=5$.
The five paths below the row are all possible length-five paths using
the highlighted edge. Each joins two sites with the same offset in
adjacent cubes. The paths can start in either of two cubes.}
\label{fig:paths}
\end{figure}

\subsection{How the boundary cost propagates}

The replacement can increase the cost of edges leaving $A_j$.
Only cubes in the outer layer that contain at least one break
can contribute to this increase. This observation links the comparison
on $A_j$ to that on $A_{j-1}$.

\begin{lemma}[Central cube]\label{lem:center}
Assume $\markevent_b$ and use the temporary transformed weight $M$ on
$b$. For any feasible exterior cost as in Theorem~\ref{thm:main},
each unrestricted minimizer satisfies $U_0=0$. Each minimizer under
$t_xt_y=-1$ satisfies $U_0<8dM/g+1$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:center}]
Take a minimizer of either kind. Set $\lambda=0$ for the unrestricted
case and $\lambda=1$ for the constrained case. For $1\le j\le K$,
perform the replacement of Lemma~\ref{lem:offset}. In the constrained
case also flip $x$ after the replacement. This restores the product
$-1$, since $x$ and $y$ now have the same spin. Every weight is less
than $2M$, so this repair increases $P$ by at most $4dM$. Neither
operation touches $\bd A$ or the exterior variables.

Before the repair, a change on an edge leaving $A_j$ requires that its
endpoint inside $A_j$ belong to a nonconstant cube in $A_j\setminus
A_{j-1}$. Each such cube has a broken internal edge by connectivity.
There are at most $U_j-U_{j-1}$ such cubes, each with at most
$2dn^{d-1}$ incident edges leading out. The cost increase on the
leaving edges is at most $C(U_j-U_{j-1})$.

The original contribution from $E(A_j)$ was at least
$(M-\epsilon)U_j+(m-\epsilon)V_j$. All new breaks there before the
repair lie between cubes. By Lemma~\ref{lem:offset} their mean cost
is at most $(m+\epsilon)(U_j+V_j)$. Comparing with the minimizer
and averaging over $a$ gives
\[
 (g-2\epsilon)U_j-2\epsilon V_j
 \le C(U_j-U_{j-1})+4dM\lambda .
\]
Since $2\epsilon V_j\le g/8$ and $g-2\epsilon\ge g/2$, we obtain
\begin{equation}\label{eq:layer}
 \frac g2 U_j\le C(U_j-U_{j-1})+D,
 \qquad D=\frac g8+4dM\lambda .
\end{equation}
Thus any excess over the allowance $2D/g$ grows from layer to layer.
Indeed, using $U_j\ge U_{j-1}$ on the left of \eqref{eq:layer} yields
\[
 U_j-\frac{2D}{g}
 \ge \left(1+\frac{g}{2C}\right)\left(U_{j-1}-\frac{2D}{g}\right).
\]
If $U_0\ge2D/g+1/2$, iteration and \eqref{eq:scale} would give
$U_K>dn^d(2K+1)^d$, more than the number of internal edges of all
the cubes in $A_K$. Consequently
\[
 U_0<\frac34+\frac{8dM}{g}\lambda .
\]
Integrality gives $U_0=0$ in the unrestricted case.
\end{proof}

\section{The single defect and the energy difference}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)}]
Continue to use the temporary weight $M$. By Lemma~\ref{lem:center}
every unrestricted minimizer is constant in $B_0$. In particular
it has $t_xt_y=+1$, so the unrestricted and positive-product
minimizing sets coincide.

Fix any negative-product minimizer. Consider the $R-2$ shells
\[
 \{v:\norm{v-x}=r\},\qquad 2\le r\le R-1 .
\]
Edges with both endpoints on one shell are disjoint from those of
every other shell. Since $R-2>8dM/g+1$, Lemma~\ref{lem:center} gives
a shell with no broken edge along it. Each shell is connected for
$d\ge2$. Its faces are connected, and opposite faces are joined by
a face perpendicular to them. The shell therefore has a single spin
value, say $a_0$.

Let $S$ be the sites strictly inside this shell with spin $-a_0$.
Exactly one of $x,y$ belongs to $S$. Compared with filling the interior
with $a_0$, the increase in $P$ is precisely the weight of $\partial S$.
Every edge counted lies inside $B_0$, since even an edge exiting the
interior ends on the shell. The fully filled interior is just a
reference for comparing feasible choices of $S$.

If $|S|\ge2$, take two sites in $S$ differing in coordinate $i$.
In each direction $e_k$ with $k\ne i$ at least two distinct lines
parallel to $e_k$ meet $S$. At least one line parallel to $e_i$ meets
it as well. On each occupied line the two extremal sites give two
boundary edges, so $|\partial S|\ge2(2(d-1)+1)=4d-2$. In particular
\[
 \sum_{e\in\partial S} w_e
 \ge (4d-2)(M-\epsilon)>2d(M+\epsilon).
\]
The strict inequality follows from
$\epsilon/M<1/(2d+1)\le(d-1)/(3d-1)$ for $d\ge2$.
Either singleton $\{x\}$ or $\{y\}$ respects the product constraint
and costs at most $2d(M+\epsilon)$. Their costs are $M+h_x$ and
$M+h_y$, respectively. The event $h_x<h_y$ leaves just the choice
$S=\{x\}$.

Flipping $x$ in any positive-product minimizer now adds $M+h_x$ to
$P$. In any negative-product minimizer it saves exactly $M+h_x$.
Write $\widetilde L_\pm$ for the temporary minimum total energies.
These two comparisons give
\[
 \widetilde L_-\le\widetilde L_++2(M+h_x),\qquad
 \widetilde L_+\le\widetilde L_--2(M+h_x).
\]
Both inequalities are equalities. Every minimizer therefore maps to a
minimizer, and the flip is its own inverse. Restoring the actual weight
$sJ_b$ adds $(M-sJ_b)t_xt_y$ to the total energy. This leaves both
minimizing sets unchanged and subtracts $2(M-sJ_b)$ from the difference
$\widetilde L_--\widetilde L_+$. Undoing the change of spins commutes
with the flip of $x$, proving \eqref{eq:pair}.
\end{proof}

\section{Ground states and the density of marks}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(ii)}]
Fix a marked bond, a ground state $\sigma$ and any finite $S$ with
$b\in\partial S$. Take a finite box containing $A\cup S$ in its
interior and fix the spins outside the box to their values in $\sigma$.
The interactions with these fixed spins are included in the finite
energy. All terms other than $H_A$ have the allowed form $W$,
with $\xi$ the variable spins of the box outside $A$.

The restriction of $\sigma$ is an unrestricted minimizer, since any
competitor differs from it by a finite flip. By part~(i), flipping
$x$ reaches a minimum in the opposite class. The competitor
$\sigma^S$ also belongs to this class. Hence
\[
 Q_\sigma(S)\ge Q_\sigma(\{x\})=|h_x+sJ_b|.
\]
This reasoning applies to every such $S$, with no bound on its extent.

For any nonempty finite $T$, the edge set $\partial T$ is finite and
nonempty. For each choice of signs $\delta_e=\pm1$ on it,
$\sum_{e\in\partial T}\delta_e J_e$ is nonzero almost surely by
conditioning on all but one edge. There are countably many such choices
of $T$ and signs. On their common full-probability event no nonempty
finite flip can have zero cost in \emph{any} configuration. If equality
held above for $S\ne\{x\}$, flipping $S\mathbin{\triangle}\{x\}$ in
$\sigma^{\{x\}}$ would have zero cost. This proves the asserted
simultaneous uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iv)}]
All scales were fixed before taking $L\to\infty$. Fix $i$ and take an
integer $q$ greater than the diameter of $A$ in the maximum norm.
In each residue class of $x$ modulo $q\Z^d$, the indicators of
$\markevent_{(x,x+e_i)}$ are iid because their defining cubes are
disjoint. Order the sites of each class by increasing maximum norm,
breaking ties deterministically. The strong law gives convergence of
the average in each class over $Q_L$ to the common mark probability.
Combining the finitely many classes gives the same limit over $Q_L$.
Omitting sites with $x+e_i\notin Q_L$ changes the count by at most
$(2L+1)^{d-1}$ for integral $L$. This proves the limit in every
direction simultaneously.
\end{proof}

\section{Excitations and conditional support}\label{sec:excitation}

For the intrinsic minimum we could fix all spins outside a sufficiently
large box. An excitation selected in infinite volume can in principle
change infinitely many spins. To identify it we use the consistency of
constrained minima on nested sets and the dependence of exterior costs
on boundary spins. We specify these assumptions in full.

\subsection{The data and their consistency}

For $U\subseteq V$ let $\Sigma_U$ be the spin configurations on $U$
modulo simultaneous reversal, with $\Sigma_\varnothing$ a singleton.
Agreement on $U$ means equality of the restricted classes, even for a
disconnected $U$. On $\Sigma_V$ use the topology of convergence of the
edge products. This determines the class since products along a path
give the relative spins at its endpoints. Equivalently, one can fix
the spin at the origin and use the product topology on the other spins.

Index the data by finite connected $B\subset V$ and also by
$B=\varnothing$. For each $B$ the coordinates $\omega_B$ consist of
a full state $\alpha^{B,\eta}\in\Sigma_V$ for each prescription
$\eta\in\Sigma_B$ and real exterior energy differences
$\Delta_B(\eta,\eta')$ for all pairs of prescriptions. The total
differences are
\[
 \Phi_B(\eta,\eta')=H_B(\eta)-H_B(\eta')+\Delta_B(\eta,\eta').
\]
We use the product topology on $\omega=(\omega_B)_B$.
The following conditions are those of \cite[Definition~10.2]{Pei}.
The first three encode the restriction, additivity, independence and
consistency properties used in the half-plane by Arguin, Damron,
Newman and Stein \cite[pp.~6--8, Lemma~2.4 and equation~(7)]{ADNS}.
The fourth is an additional locality assumption. Conditions X1, X3
and X4 are required almost surely, and X2 is a property of the joint law.

\begin{description}
\item[X1.] For each $B$, $\alpha^{B,\eta}|_B=\eta$ and
$\Delta_B(\eta,\eta')+\Delta_B(\eta',\eta'')=\Delta_B(\eta,\eta'')$
for all prescriptions.
\item[X2.] For each $B$, the couplings $J_{E(B)}$ are independent
of $(\omega_B,J_{E\setminus E(B)})$ jointly.
\item[X3.] Let $B\subseteq A$ be two index sets. A strict minimizing
extension of $\eta\in\Sigma_B$ is a $\zeta\in\Sigma_A$ restricting to
$\eta$ with $\Phi_A(\theta,\zeta)>0$ for every other such extension
$\theta$. Whenever it exists,
$\alpha^{B,\eta}=\alpha^{A,\zeta}$. If $\zeta'$ is also a strict
minimizing extension of $\eta'$, then
$\Phi_B(\eta,\eta')=\Phi_A(\zeta,\zeta')$.
\item[X4.] If $A\ne\varnothing$ and two prescriptions $\zeta,\zeta'$
on $A$ agree on $\bd A$, then $\Delta_A(\zeta,\zeta')=0$ and the full
states $\alpha^{A,\zeta},\alpha^{A,\zeta'}$ agree on
$(V\setminus A)\cup\bd A$.
\end{description}

Write $\alpha$ for the state of the empty prescription. For $B=\{x,y\}$
each prescription is specified by its product $p=\pm1$.
Write $p_0=\alpha_b$ and define
\[
 \alpha^b=\alpha^{B,-p_0},\qquad
 F_b=\frac12\big|\Phi_B(-1,+1)\big| .
\]
The normalization makes $F_b$ the distance from $J_b$ to the value
where the two energies coincide with $\Delta_B$ fixed. The two
complementary sets of sites on which representatives of $\alpha^b$
and $\alpha$ can differ are well defined. If one is finite we denote
it by $D_b$.

\subsection{From the box to all support points}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iii)}]
Fix the joint law. We give the needed box comparison
\cite[Lemma~11.5(a)--(c)]{Pei} directly. For a fixed cube $A$ and
reference $\rho\in\Sigma_A$ minimize the function
\[
 \Psi_A(\zeta)=\Phi_A(\zeta,\rho)
 =H_A(\zeta)+\Delta_A(\zeta,\rho)-H_A(\rho).
\]
By X1, differences of $\Psi_A$ are the corresponding $\Phi_A$.
By X1 and X4, $\Delta_A(\zeta,\rho)$ depends on $\zeta$ only through
its boundary class. Thus $\Psi_A$ lifted to spin assignments has exactly
the form allowed in part~(i), and its minimizing classes are obtained
by taking the quotient by global reversal.

Almost surely there are no ties between distinct classes. Indeed,
connectedness of $A$ gives an internal edge on which their products
differ. Given $\omega_A$, the exterior couplings and all remaining
internal couplings, X2 and the iid marginal leave this edge with its
atomless law. Its coefficient in the difference is $2$ or $-2$.
A countable union excludes ties for every pair in every cube under
consideration. In particular, all the minimizing extensions used below
are strict.

Take a marked $b$ and its cube $A$. By X3 for the empty prescription,
the unrestricted minimum class $\zeta_0$ gives $\alpha^{A,\zeta_0}=\alpha$.
By X1 its product at $b$ is $p_0$. It thus minimizes in the $p_0$ class
as well. By part~(i), the minimizing class at $-p_0$ is
$\zeta_1=\zeta_0^{\{x\}}$. Apply X3 to the two prescriptions on
$B=\{x,y\}$ to obtain
\[
 \alpha^b=\alpha^{A,\zeta_1},\qquad
 \Phi_B(-p_0,p_0)=\Phi_A(\zeta_1,\zeta_0)=2|h_x+sJ_b| .
\]
Since $\zeta_0,\zeta_1$ agree on $\bd A$, X4 lets us choose full
representatives agreeing on the exterior and on $\bd A$ together.
By X1 the second representative on $A$ is the first one flipped at
$x$, possibly followed by global reversal. Agreement at any one vertex
of the nonempty boundary rules out that reversal. Hence
$\alpha^b=\alpha^{\{x\}}$ on the full lattice and $D_b=\{x\}$.

The data space is a countable product of compact metrizable spin spaces
and real coordinate spaces, so a regular conditional law given $J$
exists. By countability of the bonds, for almost every $J$ the equalities
for $\alpha^b$ and $F_b$ hold at every marked bond with conditional
probability one. For this fixed $J$ they define a closed set in the
data space. Indeed, the choice of opposite product reads one discrete
coordinate of $\alpha$, flipping $x$ is continuous, and $F_b$ uses only
the two-site energy difference. The intersection of these closed sets
contains the whole conditional support. This last step needs no passage
of strict minimality to support points.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}